\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,top=1.00in,bottom=0.96in,left=1.05in,right=1.05in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{hyperref}

\hypersetup{hidelinks,pdfauthor={Daniel Kmita and Carlos Lizama},pdftitle={Real-zero thresholds and complex perturbations of Mittag-Leffler functions},bookmarksnumbered=true}
\makeatletter
\def\ps@paper{\let\@mkboth\@gobbletwo
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\itshape Zeros of Mittag--Leffler functions\hfil\normalfont\small\thepage}\vskip4pt\hrule height.25pt}}
  \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries}{.}{.55em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\G}{\Gamma}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Log}{Log}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\D}{\mathcal D}
\begin{document}
\begin{center}
{\LARGE\bfseries Real-zero thresholds and complex perturbations\\[4pt] of Mittag--Leffler functions\par}
\vspace{.85em}
\begin{minipage}[t]{.49\linewidth}
\centering
{\large\scshape Daniel Kmita\par}
\vspace{.3em}
\footnotesize
Departamento de Matemática\\
Universidade Federal de Santa Catarina\\
Florianópolis, SC, Brazil\\[2pt]
\href{mailto:danieljkm77@gmail.com}{\texttt{danieljkm77@gmail.com}}
\end{minipage}\hfill%
\begin{minipage}[t]{.51\linewidth}
\centering
{\large\scshape Carlos Lizama\par}
\vspace{.3em}
\footnotesize
Departamento de Matemática y Ciencia de la Computación\\
Universidad de Santiago de Chile\\
Santiago, Chile\\[2pt]
\href{mailto:carlos.lizama@usach.cl}{\texttt{carlos.lizama@usach.cl}}
\end{minipage}
\end{center}
\begin{abstract}
For each real $a>2$, we prove that the parameters $b>0$ for which the two-parameter Mittag--Leffler function $E_{a,b}$ has only real zeros form an interval $(0,b_*(a)]$. At its endpoint the two zeros nearest the origin coalesce. The boundary is real analytic, $b_*(a)/a$ is strictly increasing, and $b_*(a)/a^2$ converges to $1/\log(1/q_1)$, where $q_1$ is the first spectral value of the partial theta function. For every nonreal order $a$ with $\Re a>0$, we prove that $E_{a,b}$ has infinitely many nonreal zeros for every $b>0$. In the region $\Re(1/a)<1/2$ we locate all sufficiently large zeros with an exponentially small phase error. This yields a rotation law under imaginary perturbations of $a$ and distinguishes the motion of the large zeros from the square-root splitting of the first double zero.
\end{abstract}
\thispagestyle{plain}

\section{Introduction}
The two-parameter Mittag--Leffler function is the entire function
\begin{equation}\label{defE}
 E_{a,b}(z)=\sum_{n=0}^\infty\frac{z^n}{\Gamma(an+b)},\qquad \Re a>0.
\end{equation}
Our second parameter $b$ is real and positive unless holomorphic dependence on parameters is explicitly under consideration. For real $a$, all real zeros are negative. For $a>2$ every sufficiently large zero is real. Can a nonreal pair appear as $b$ grows and all zeros become real again at a later parameter?

Ostrovskii and Peresyolkova \cite{op} studied the parameter set on which all zeros are real and negative. Popov and Sedletskii \cite{ps} established localization and simplicity in explicit regions and sufficient conditions for nonreal zeros. Kim \cite{kim} enlarged the region of real zeros for large orders. Garrappa, Gerhold, Popolizio and Simon \cite[pp.~22--23]{ggps} isolated the question of persistence under arbitrary positive increments of $b$ in their study of a global modulus inequality. The recurrence in $b$ gives persistence for integer increments. For noninteger increments, the issue is to control the first two zeros through their collision.

\begin{theorem}[The real-zero threshold]\label{main}
For each real $a>2$ there exists a unique $b_*(a)>2a-1$ with the following properties.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item If $0<b<b_*(a)$, all zeros of $E_{a,b}$ are negative and simple.
\item At $b=b_*(a)$ the zero nearest the origin is negative and double. Every other zero is negative and simple.
\item If $b>b_*(a)$, there is at least one nonreal conjugate pair. Only finitely many zeros are nonreal.
\end{enumerate}
For $a\ge3$ one has $b_*(a)<a^2-a+2$, and for $a>6$ one has $b_*(a)>a^2/2-a$.
\end{theorem}

The proof uses two descriptions of the same oscillation. For $2<a\le3$, removal of the leading poles gives a forced harmonic oscillator whose forcing has a single maximum. For $a\ge3$, a three-coefficient inequality bounds the transition from above, and a contour estimate controls every oscillation after the first. Both arguments use the large-disk zero count in \cite{ps}. The proof is analytic throughout.

\begin{theorem}[Shape and scale of the boundary]\label{shape}
The function $b_*$ is real analytic on $(2,\infty)$ and satisfies $a b_*'(a)>b_*(a)$. Moreover,
\begin{equation}\label{theta-limit}
 \lim_{a\to\infty}\frac{b_*(a)}{a^2}=\frac{1}{\log(1/q_1)}=0.8520736956\ldots,
\end{equation}
Here $q_1=0.3092493386\ldots$ is the first spectral value of the partial theta function, characterized in Section~\ref{sec:shape}.
\end{theorem}

For nonreal orders the real-zero question has a different answer, including at orders arbitrarily close to the real interval $(2,\infty)$.
\begin{theorem}[Nonreal orders]\label{complexmain}
If $\Re a>0$ and $\Im a\ne0$, then $E_{a,b}$ has infinitely many nonreal zeros for each $b>0$.
\end{theorem}
The complex-order theory of $E_{a,1}$ goes back to Wiman and Lipka \cite{wiman,lipka}. Wong and Zhao \cite{wz} treat Stokes asymptotics for the generalized Mittag--Leffler function, including complex parameters. We give a direct right-half-plane contour proof adapted to the zeros. In Section~\ref{sec:large} we obtain an exhaustive large-zero expansion on $\Re(1/a)<1/2$ and derive the rotation of individual zeros. Section~\ref{sec:local} describes the branching of the critical pair and its consequence for the modulus inequality.

\section{Separation of the first two zeros}\label{sec:sep}
Fix a real $a>2$ and abbreviate $E_b=E_{a,b}$. Set
\[
 H_b(t)=t^{b-1}E_b(-t^a),\quad
 \theta=\pi/a,\quad c=\cos\theta,\quad d=\sin\theta,\quad v=\theta/d.
\]
We use $t_j(b)=v(b+ja-1)$, $T_b=t_2(b)$ and $P=2\pi/d$, so $t_{2k}(b)=T_b+(k-1)P$. We call $0<t<T_b$ the first interval. Two facts from Popov and Sedletskii \cite[Thms.~2.1.4, 2.2.2 and 3.1.1]{ps} will be used repeatedly. For fixed $a,b$ and all sufficiently large $j$, the disk $|z|\le t_j(b)^a$ contains exactly $j$ zeros counted with multiplicity. For $0<b\le 2a-1$ all zeros are negative and simple. In the variable $z=-t^a$, the first is in $(0,t_1(b))$ and the $j$th in $(t_{j-1}(b),t_j(b))$ for $j\ge2$.

If $G=E_b$ has only real zeros $-r_j$, its order $1/a<1$ gives a genus-zero product. The recurrence $E_{b-1}=(b-1)G+azG'$ yields
\begin{equation}\label{inter}
 \frac{E_{b-1}(z)}{G(z)}=b-1+a\sum_j\frac{z}{z+r_j}.
\end{equation}
In the upper half-plane the imaginary part is positive. On every real gap the quotient has positive derivative, hence at most one zero, necessarily simple. In particular this holds between $-r_1$ and $0$. Real-rootedness passes to the predecessor for $b>1$. If the zeros of $G$ are simple then $E_{b-1}$ does not vanish at them, so simplicity also passes to the predecessor. Existence of a nonreal zero consequently persists under positive integer increments of $b$.

\begin{lemma}\label{sep}
Fix $1<L<U$. Suppose $H_b(T_b)>0$ on $[L,U+1]$ and $E_U$ has a nonreal zero. On $[L,U]$ assume the following first-interval count.
\begin{enumerate}
\item If $H_b$ is negative somewhere in the first interval, it has at least two zeros there and all zeros of $E_b$ are negative and simple.
\item If $H_b$ is nonnegative on the first interval and vanishes there, it has exactly one zero there, of multiplicity two, and all other zeros of $E_b$ are negative and simple.
\end{enumerate}
Assume either $L=2a-1$, or $L+1<U$ and $H_{L+1}$ is negative somewhere in its first interval. Then the threshold in Theorem~\ref{main} exists in $(L,U)$, and in the second case it exceeds $L+1$.
\end{lemma}
\begin{proof}
Termwise beta integration gives, for $h>0$,
\begin{equation}\label{beta}
 H_{b+h}(t)=\frac1{\G(h)}\int_0^t(t-s)^{h-1}H_b(s)\dd s.
\end{equation}
Let $m(b)=\min_{0\le u\le1} E_b(-(uT_b)^a)$. This minimum is continuous. If $m(b)\ge0$, the integral gives $H_{b+h}>0$ up to $T_b$. Strict positivity at $T_b$ and continuity in $(b,t)$ give positivity from $T_b$ to $T_{b+h}$ for every sufficiently small $h>0$. The normalized function at $u=0$ is positive. Thus $\{m\ge0\}$ is closed and extends to the right of each of its points within $[L,U+1]$. By taking the supremum of each such right interval, nonnegativity persists to $U+1$. At any later parameter $b'$ it is strict: for $t<T_{b'}$ apply \eqref{beta} from a smaller parameter close enough that its endpoint exceeds $t$, and use the endpoint hypothesis at $T_{b'}$.

The count forces $m(U)>0$. At $L$ in the first case the localized first two simple roots give $m(L)<0$. In the second case $m(L+1)<0$. By continuity the initial interval of negativity ends at $b_*<U$, with $m(b_*)=0$ attained in the interior. The count proves the claims down to $L$. Below $L$ use the quoted localization in the first case and integer descent from $[L,L+1]$ in the second.

For $b_*<b\le b_*+1$ the first interval is strictly positive. The predecessor has at least two zeros, counted with multiplicity, before $T_{b-1}<T_b$, by the first-interval count or low-parameter localization. Here $b-1>0$. If $E_b$ had only real zeros, these predecessor zeros would lie strictly between its first zero and the origin, in contradiction with \eqref{inter}. Positive integer translates cover all larger parameters. The finiteness of the nonreal zeros for fixed $a>2$ follows from the large-zero asymptotics in \cite{ps}, or from Theorem~\ref{high} below.
\end{proof}

\section{A forced oscillator for \texorpdfstring{$2<a\le3$}{2<a<=3}}
\label{sec:osc}For $2<a<3$ the function $K(s)=(s^2-2cs+1)/(1+s^a)$, on the principal branch, has the Stieltjes representation
\begin{equation}\label{stieltjes}
 K(s)=\frac{\sin(\pi a)}{\pi}\int_0^\infty
 \frac{r^a(r^2+2cr+1)}{1+2r^a\cos(\pi a)+r^{2a}}\,\frac{\dd r}{s+r}.
\end{equation}
Indeed both principal-sheet poles cancel. Cauchy's formula on a keyhole contour gives \eqref{stieltjes} from the imaginary part on the upper edge of the cut, since $K$ is bounded at zero and $K(s)=O(|s|^{2-a})$ at infinity. The integrand has positive density since $2<a<3$. At $a=3$, $K(s)=1/(s+1)$. In both cases $K$ is the Laplace transform of a positive decreasing kernel $k$ with $\int k=K(0)=1$.

For $b\ge L=2a-1$ put $p=b-a>1$, $Y_b(t)=e^{-ct}H_b(t)$ and
\[
 W_b(t)=\left(\frac{e^{-ct}t^{p-1}}{\G(p)}\right)*\left(e^{-ct}k(t)\right).
\]
All convolutions are on the positive half-line. The transform $\widehat H_b(s)=s^{a-b}/(1+s^a)$ shows that
\begin{equation}\label{osc}
 Y_b(t)=\frac1d\int_0^t\sin(d(t-u))W_b(u)\dd u.
\end{equation}
The forcing $W_b$ is positive, integrable, and unimodal. This is the strong unimodality of the gamma density \cite{ibr}; here is a direct proof. Let $g(t)=e^{-ct}t^{p-1}\mathbf{1}_{\{t>0\}}$ and truncate the decreasing factor $e^{-ct}k(t)$ at height $M$. Extended by zero to the negative half-line, the distributional derivative of the truncation is $A\delta_0-\nu_M$, where $A$ is its initial right limit and $\nu_M$ is a positive measure on $(0,\infty)$. For $t>0$, the derivative of the convolution divided by $g(t)$ is
\[
 A-\int e^{cu}(1-u/t)_+^{p-1}\,\nu_M(\dd u).
\]
This decreases with $t$, so the convolution is unimodal. Passing to the limit preserves $W_b(y)\ge\min\{W_b(x),W_b(z)\}$ for $x<y<z$. Also $W_b=Y_b''+d^2Y_b$ is real analytic on $(0,\infty)$, tends to zero at the origin ($b>3$), and is integrable and nonconstant. It therefore strictly increases to a mode and strictly decreases afterwards.

Before and at the mode, \eqref{osc} gives $Y_b(t)>0$: integration by parts expresses it as $d^{-2}\int_0^t(1-\cos(d(t-u)))\dd W_b(u)$. At or beyond the mode,
\begin{equation}\label{shift}
 Y_b(t+P)-Y_b(t)=-\frac1d\int_0^{P/2}\sin(du)\big[W_b(t+u)-W_b(t+u+P/2)\big]\dd u<0.
\end{equation}
To evaluate the limiting sinusoid in \eqref{osc}, use integrability of $W_b$ and the removable value at $c+id=e^{i\theta}$:
\[
 \widehat W_b(id)=(c+id)^{a-b}K(c+id)=\frac{2id}{a}e^{i(1-b)\theta}.
\]
Thus $Y_b(t)-(2/a)\cos(dt-(b-1)\theta)\to0$. For each $k\ge1$, $Y_b(t_{2k})>0$: before the mode this follows directly, and afterwards its period translates decrease to $2/a$.

A negative point of the first interval lies after the mode. By \eqref{shift}, translating forward by periods gives a negative point $s\in(T_b-P,T_b)$ and negative points $s+jP$ for all $j\ge1$. The positive endpoints $T_b+jP$ therefore give $2k$ distinct real zeros before $t_{2k}$, exhausting the disk count. If the first interval is nonnegative with an interior zero $s$, then $s$ is after the mode and $s>T_b-P$, for otherwise $Y_b(s+P)<0$ would contradict nonnegativity on $(0,T_b]$. The same count uses its even multiplicity and $2k-2$ further simple crossings. This proves the counting property of Lemma~\ref{sep}.

An upper parameter $U$ always exists: real rootedness forces $E_b'(0)^2-E_b(0)E_b''(0)\ge0$ by the genus-zero product, whereas $\G(b)\G(b+2a)/\G(b+a)^2\to1$ as $b\to\infty$. For a sufficiently large $U$ this inequality fails. This proves the threshold assertion of Theorem~\ref{main} for $2<a\le3$.

\section{Three coefficients and a pair of poles for \texorpdfstring{$a\ge3$}{a>=3}}
\label{sec:coeff}Choose
\begin{equation}\label{band}
 U=a^2-a+2,\qquad B=a^2/2-a,\qquad L=\max(2a-1,B-1).
\end{equation}
Normalize $F(z)=\G(b)E_b(Sz)=1+z+B_2z^2+B_3z^3+\cdots$, where $S=\G(b+a)/\G(b)$, and write
\[
 D_j=\log\G(b+(j-1)a)-2\log\G(b+ja)+\log\G(b+(j+1)a).
\]
If the normalized zeros are all negative, let $p_j$ be the sum of the $j$th powers of their reciprocal moduli. Newton's identities and Cauchy--Schwarz give
\begin{align*}
 p_1=1,\quad p_2=1-2B_2,\quad p_3=1-3B_2+3B_3,\qquad p_2^2\le p_1p_3.
\end{align*}
Since $1/B_2=e^{D_1}$ and $B_3/B_2^2=e^{-D_2}$, a necessary condition is
\begin{equation}\label{moment} e^{D_1}+3e^{-D_2}\ge4.\end{equation}
At $b=U$, set $X=a^2+3/2$. The trigamma bounds $1/u\le\psi'(u)\le1/(u-1/2)$ for $u>1/2$ follow from its series by integral and midpoint comparison. Each $D_j$ is $a^2$ times the integral of $\psi'(b+ja+as)$ against $1-|s|$ on $[-1,1]$. Jensen's inequality and the identity $1/(X+as)=1/X-as/X^2+a^2s^2/[X^2(X+as)]$ imply
\[
 D_2\ge\frac{a^2}{a^2+a+2},\qquad D_1\le\frac{a^2}{X}+\frac{a^4}{6X^2(X-a)}\le\frac{a^2}{a^2+5/4}.
\]
The last inequality follows from $\tfrac32(X-a)\ge a^2$ for $a\ge3$. Lemma~\ref{arith}(i) below now contradicts \eqref{moment}, giving a nonreal zero at $U$.

For $a\le6$ the lower parameter is already $2a-1$. For $a>6$ take $b=L+1=B$. The same lower trigamma bound gives $D_1\ge a^2/(b+a)=2$. In $F(-2)$ the alternating tail starting at degree three has negative sum, since coefficient ratios decrease and the degree-two to degree-one term ratio is $2B_2<1$. Therefore $F(-2)\le-1+4e^{-2}<0$. The test point is before $T_b$: integrating $\psi(u)<\log u$ and using concavity gives $S^{1/a}\le b+a/2$, and $2^{1/a}<1+1/a$ by strict concavity of $x^{1/a}$. Hence $(2S)^{1/a}<(1+1/a)(b+a/2)<b+2a-1<T_b$ at $b=B$.

\subsection*{Sign at the oscillatory endpoints}
For $b\in[L,U+1]$ set $m=\lceil b/a\rceil-1$ and $\nu=b-ma\in(0,a]$. Repeatedly applying $H_b=t^{b-a-1}/\G(b-a)-H_{b-a}$ writes $H_b=P_b+(-1)^m H_\nu$. At $t\ge T_b>b$, $P_b$ is an alternating sum of decreasing terms, since $\G(w+a)/\G(w)<(w+a)^a$ for $w>0$. In particular
\begin{equation}\label{pb}0\le P_b(t)\le p(t):=t^{y-1}/\G(y),\qquad y=b-a.\end{equation}
Deform the inverse Laplace contour of $H_\nu$ to the rays $\arg s=\pm\phi$, where $2\pi/3\le\phi<\pi$ and $|\cos(a\phi/2)|\ge1/3$. Such a choice is possible because each gap in which $|\cos u|<1/3$ has length $2\arcsin(1/3)<\pi/3$. The symbol $s^{a-\nu}/(1+s^a)$ is bounded at zero and $O(|s|^{-\nu})$ at infinity, so the small circle vanishes and the large arcs vanish by the exponential factor and Jordan's estimate. Since $|1+r^ae^{ia\phi}|\ge(1+r^a)/3$, the ray integral is bounded by $6/(\pi t)$, by integrating $(3/\pi)e^{-rt/2}r^{a-\nu}/(1+r^a)$. The first pair of residues contributes $A(t)\cos(dt-(b-1)\theta)$ in $H_b$, where $A(t)=2e^{ct}/a$. For any remaining pair with $(2j+1)\theta<\phi$, the cosine gap satisfies
\[
 c-\cos((2j+1)\theta)=2\sin(j\theta)\sin((j+1)\theta)\ge8j^2/a^2.
\]
Indeed $j\theta<\pi/2$, $\sin(j\theta)\ge 2j/a$, and $(2j+1)\theta<\pi$ implies $\sin((j+1)\theta)\ge\sin(j\theta)$. Write $t_0=T_L\ge\max(4a-2,a^2/2)$. For every $t\ge T_b$, relative to $A(t)$ the ray integral and all remaining pole pairs together have modulus at most
\begin{equation}\label{qbound}
 Q\le\frac{3a}{\pi t_0}e^{-ct_0}+\frac1{e^{8t_0/a^2}-1}<\frac1{20}.
\end{equation}
Here $c\ge1/2$, $t_0\ge10$ and $a/t_0\le3/10$. Equations \eqref{pb}--\eqref{qbound} give positive signs at every $t_{2k}(b)$, including for $b\in[U,U+1]$.

For odd indices $n\ge3$ and $L\le b\le U$, the ratio $p/A$ is at most its value at $b=U$, $t=t_3(U)$. To see this put $D=4a-1$ and note $t_3(b)=v(y+D)$. At $U$, $y=a^2-2a+2$ and $y+D=(a+1)^2$. Since $1-\theta\cot\theta<4/a^2$ (see \eqref{trig} below), $(a+1)^2\theta\cot\theta>(a-1)^2=y-1$. The difference $ct_3(b)-(y-1)$ decreases with $b$, as $vc<1$. Hence $p/A$ decreases in $t$ for $t\ge t_3(b)$. Along $t=t_3(b)$, its logarithmic derivative in $b$ is bounded below by
\[
 \log v+1-vc+\log(1+D/y)-\frac{D}{y+D}-\frac1{y+D}\ge0.
\]
Indeed $\psi(y)<\log y$, $-\log(1-w)-w\ge w^2/2$ at $w=D/(y+D)$, and $D^2\ge2(U+3a-1)=2(a+1)^2$. By Lemma~\ref{arith}(ii) the endpoint ratio is $<e^{-1/5}$. Hence $p/A+Q<1$ and $H_b(t_n(b))<0$ for all odd $n\ge3$. These alternating signs give the counting property of Lemma~\ref{sep}: a negative interior value gives two distinct roots in the first interval, and the alternating signs give $n-2$ further crossings before $t_n$, exhausting the disk count for arbitrarily large $n$; a nonnegative interior zero counts at least twice. Theorem~\ref{main} follows for $a\ge3$.

\section{The critical curve and the partial theta limit}\label{sec:shape}
Write $H(a,b,t)=H_b(t)$ to display the dependence on the order. Let $\tau(a)$ be the first positive zero of $H(a,b_*(a),\cdot)$. The construction gives $0<\tau(a)<T_{b_*(a)}$. Normal convergence of \eqref{defE} on compact subsets of $\{\Re a>0\}\times\mathbb C^2$ follows from Stirling's formula. Thus $H$ is real analytic for $t>0$, and has a holomorphic extension around each such point, with a local logarithm for $t$.

\begin{proposition}[Transversality and slope]\label{slope}
The functions $b_*$ and $\tau$ are real analytic on $(2,\infty)$. At $b=b_*(a)$, $\tau=\tau(a)$, set
\[
 I_j=\int_0^\tau\frac{H(a,b,s)}{(\tau-s)^j}\dd s,\qquad j=1,2 .
\]
Then $I_1,I_2>0$ and
\begin{equation}\label{slope-eq}
 \partial_bH(a,b,\tau)=I_1,\qquad
 \partial_t\partial_b H(a,b,\tau)=-I_2,\qquad
 a b_*'(a)=b_*(a)-1+\tau I_2/I_1>b_*(a).
\end{equation}
\end{proposition}
\begin{proof}
At the first zero $H=H_t=0$, $H_{tt}>0$, and $H(a,b,s)>0$ for $0<s<\tau$. In \eqref{beta} at $t=\tau$, divide by $h$ and let $h\downarrow0$. Since $h\Gamma(h)\to1$ and $H$ vanishes quadratically at $\tau$, dominated convergence gives $H_b=I_1$, where subscripts in this proof denote partial derivatives. As $H(a,b,0)=0$ and $b>3$, time differentiation in \eqref{beta} transfers to the old integrand $H_t$. Its linear vanishing at $\tau$ permits the same limit. Integration by parts gives
\[
 H_{tb}=\int_0^\tau\frac{H_t(a,b,s)}{\tau-s}\dd s=-I_2 .
\]
The Jacobian of $(H,H_t)$ with respect to $(b,t)$ at the collision has determinant $I_1 H_{tt}>0$.

To identify the local implicit branch, first consider a sequence $a_k\to a>2$. Choose any $\bar b>b_*(a)$. A nonreal zero at $(a,\bar b)$ persists in a disk disjoint from the real line by Rouché's theorem, so $b_*(a_k)<\bar b$ eventually. The threshold lower bound and $\tau(a_k)<T_{b_*(a_k)}$ give boundedness of both coordinates. The first zeros stay away from $t=0$ by local uniform convergence of $E_{a_k,b_*(a_k)}$ and positivity of its constant term at any limiting parameter. Along a convergent subsequence the limiting function has only real zeros by Hurwitz's theorem and has a multiple zero at the limiting $t$. Theorem~\ref{main} forces both limits to be $b_*(a)$ and $\tau(a)$. The implicit function theorem now gives analyticity.

Each term of the series for $H$ is $(-1)^n t^{an+b-1}/\Gamma(an+b)$. Termwise differentiation gives the identity
\begin{equation}\label{param-id}
 a H_a=tH_{tb}-(b-1)H_b-H .
\end{equation}
Differentiating $H(a,b_*(a),\tau(a))=0$ and using $H_t=0$ proves the equality in \eqref{slope-eq}. Finally $\tau/(\tau-s)>1$ for $0<s<\tau$, so $\tau I_2>I_1$.
\end{proof}

In particular $b_*(a)/a$ is strictly increasing. The simplicity regions of Popov and Sedletskii \cite{ps} and Kim \cite[Thm.~1.1.3]{kim}, combined with the double zero at the threshold, give $b_*(a)>2a$ for $a\ge4$ and $b_*(a)>3a$ for $a\ge4.07$. An earlier sufficient condition for nonreal zeros is $b>a^2/\log 2-a+0.9$; see \cite[Thm.~3.1.4]{ps} and the discussion before Proposition~19 of \cite{ggps}.

\begin{corollary}[The endpoint at order two]\label{endpoint}
The functions $b_*$ and $\tau$ extend real analytically from the right to $a=2$, with $b_*(2)=3$, $\tau(2)=2\pi$, and
\[
 b_*'(2)=1+\pi\,
 \frac{\displaystyle\int_0^{2\pi}(\sin u)/u\dd u}
      {\displaystyle\int_0^{2\pi}(1-\cos u)/u\dd u}=2.827681731\ldots .
\]
\end{corollary}
\begin{proof}
Every $\bar b>3$ gives a nonreal zero at $a=2$ by \cite[Prop.~19]{ggps}. Its persistence and $b_*(a)>2a-1$ imply $b_*(a)\to3$ as $a\downarrow2$. Here $T_{b_*(a)}\to3\pi$ and $H(2,3,t)=1-\cos t$. Its only positive zero in $(0,3\pi]$ is $2\pi$, and normalized zeros cannot tend to zero. Hence $\tau(a)\to2\pi$. At this double zero $H_{tt}=1$ and $I_1>0$. The local Jacobian argument of Proposition~\ref{slope} applies across $a=2$. In \eqref{slope-eq} substitute $u=2\pi-s$ and integrate $I_2$ by parts.
\end{proof}

\subsection{Quadratic scaling}
Write $\Theta(q,x)=\sum_{n=0}^\infty q^{n(n+1)/2}x^n$. A theorem of Kostov \cite{kostov} characterizes $q_1$: among $0<q<1$, it is the unique parameter for which $\Theta(q,\cdot)$ has only real zeros and at least one multiple zero. Its multiple zero is the rightmost zero and is double.

\begin{proposition}[The limiting entire function]\label{theta-prop}
Set $b=b_*(a)$, $S=\Gamma(b+a)/\Gamma(b)$, and $F_a(z)=\Gamma(b)E_{a,b}(Sz)$. As $a\to\infty$ one has \eqref{theta-limit} and
\[
 F_a(z)\longrightarrow\Theta(q_1,z/q_1)
 \quad\text{locally uniformly on }\mathbb C.
\]
The normalized double zero $-\tau(a)^a/S$ converges to the double zero of this limiting function.
\end{proposition}
\begin{proof}
Along any sequence tending to infinity choose a subsequence on which $b/a^2\to C\in[1/2,1]$, using Theorem~\ref{main}. If $c_n$ denotes the coefficient of $z^n$ in $F_a$, then $c_0=c_1=1$ and, for fixed $n$,
\[
 \log c_n=n\bigl(\log\Gamma(b+a)-\log\Gamma(b)\bigr)
          -\bigl(\log\Gamma(b+na)-\log\Gamma(b)\bigr)
     =-\frac{n(n-1)a^2}{2b}+o(1).
\]
Indeed $\log\Gamma(b+u)-\log\Gamma(b)=u\log b+u(u-1)/(2b)+O_n(a^{-1})$ for $0\le u\le na$ on this scale, by Stirling's formula. The genus-zero product and $F'_a(0)=1$ show that the sum of the reciprocal moduli of its zeros is one. Consequently $|F_a(z)|\le e^{|z|}$. Coefficient convergence therefore gives locally uniform convergence to $\Theta(q,z/q)$, with $q=e^{-1/C}$.

All limiting zeros are real. To retain the double zero it remains to control its location. From $T_b=v(b+2a-1)$, $\log v=O(a^{-2})$ and the same expansion,
\[
 \log(T_b^a/S)=\frac{3a^2}{2b}+o(1).
\]
Thus $\tau(a)^a/S$ stays bounded. No subsequential limit of the normalized double zero is zero since the limiting function takes the value one there. Convergence of the functions and of their derivatives gives a multiple zero at every such limit. Kostov's characterization forces $q=q_1$, $C=1/\log(1/q_1)$, and identifies the limiting zero uniquely. These conclusions hold along the original sequence. Together with Proposition~\ref{slope}, this proves Theorem~\ref{shape}.
\end{proof}

\subsection{Four values of the threshold}
The estimates admit short numerical checks which are independent of the existence proof. Table~\ref{tab:bounds} gives brackets of width $10^{-5}$. Write $G_b(x)=\Gamma(b)E_{a,b}(-Sx)$ with $S=\Gamma(b+a)/\Gamma(b)$ and $\Delta_b(x)=x^2(G_b'(x)^2-G_b(x)G_b''(x))$.

\begin{table}[htb]
\centering
\caption{Enclosures $\ell<b_*(a)<u$ and test points for both signs. The last two columns are strict upper bounds.}\label{tab:bounds}
\smallskip
\begin{tabular}{c@{\qquad}r@{\quad}r@{\quad}r@{\qquad}r@{\qquad}r}
\hline
$a$ & $\ell$ & $u$ & $x$ & $10^8G_\ell(x)$ & $10^8\Delta_u(x)$\\
\hline
$5/2$ & 4.62350 & 4.62351 & 3.005224 & $-24$ & $-44$\\
$3$   & 6.66867 & 6.66868 & 2.849237 & $-13$ & $-44$\\
$4$   & 12.03093 & 12.03094 & 2.683135 & $-40$ & $-3$\\
$5$   & 19.09347 & 19.09348 & 2.596143 & $-24$ & $-5$\\
\hline
\end{tabular}
\end{table}

Here is a procedure for checking the table. With $A_n=x^n\Gamma(b)S^n/\Gamma(b+an)$, sum $(-1)^n A_n$ for $0\le n\le20$ with weights $1,n,n(n-1)$ to obtain $G_b,xG_b',x^2G_b''$, respectively. For each entry $A_{20}/A_{19}<1/4$; log-convexity of $\Gamma$ makes subsequent ratios smaller. Each omitted weighted tail has absolute value at most $400 A_{20}$, by geometric summation, since the weighted terms decrease by a factor less than $1/2$ beyond degree $20$. Evaluating the log gamma values, powers and sums by outward-rounded intervals gives the displayed upper bounds (96-bit elementary-function evaluations suffice). The lower test point lies in the first interval, since $x^{1/a}(\ell+a/2)<T_\ell$ and $S^{1/a}\le\ell+a/2$. The negative value puts $\ell$ below the threshold by the first-interval count. In the other direction $\Delta_u<0$ violates the Laguerre inequality for a genus-zero product with only real zeros, so $u>b_*(a)$.

\section{The real-zero question in the right half-plane}\label{sec:nonreal}
We use principal powers $s^a=\exp(a\Log s)$ for $\Re s>0$. For real $R>0$ use $R^a=\exp(a\log R)$. The following inversion formula is useful both for counting nonreal zeros and for locating them.

\begin{lemma}[A vertical contour estimate]\label{laplace}
Let $\sigma=\Re a>0$, $\Re b>0$, $w\ne0$, and put $H_w(R)=R^{b-1}E_{a,b}(wR^a)$. For each $c_0>0$ such that $s^a=w$ has no solution on $\Re s=c_0$,
\begin{equation}\label{contour}
 H_w(R)=\frac1a\sum_{\substack{s^a=w\\ \Re s>c_0}}s^{1-b}e^{sR}
             +O(e^{c_0R}/R),\qquad R\ge1 .
\end{equation}
The estimate is locally uniform in $(a,b,w)$ with the line fixed and disjoint from the poles.
\end{lemma}
\begin{proof}
In a sufficiently far right half-plane the Laplace transform of $H_w$ is
\[
 L_w(s)=\frac{s^{a-b}}{s^a-w}.
\]
Indeed the absolute integrals of the series on a line $\Re s=x$ are bounded by the sum of
$|w|^n\Gamma(\sigma n+\Re b)x^{-\sigma n-\Re b}/|\Gamma(an+b)|$.
Stirling's formula bounds the gamma ratio by an exponential in $n$, which proves termwise integrability for large $x$. Gamma integration then gives the geometric series. The right-half-plane poles are simple and finite: their logarithms are $(\log w+2\pi i k)/a$ for an arbitrary fixed determination of $\log w$, with imaginary part in $(-\pi/2,\pi/2)$. The spacing of these imaginary parts is $2\pi\Re(1/a)>0$.

Shift the inversion line to $c_0$. On closed vertical strips bounded away from the imaginary axis, $L_w(s)=O(|s|^{-\Re b})$ at infinity and $L'_w(s)=O(|s|^{-\Re b-1})$. The horizontal sides vanish. Integration by parts on the new line bounds the remaining integral by $e^{c_0R}\|L'_w(c_0+i\,\cdot)\|_1/(2\pi R)$. The residue is $s^{1-b}/a$. The same bounds hold in a small compact parameter neighborhood of the stated kind.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{complexmain}]
Put $\eta=\Im a\ne0$ and $w=\exp(a\Log a)$. For $s=re^{i\phi}$ in the right half-plane the level curve $|s^a|=|w|$ has real coordinate
\begin{equation}\label{level}
 h(\phi)=|w|^{1/\sigma} e^{\eta\phi/\sigma}\cos\phi,
 \qquad -\pi/2<\phi<\pi/2 .
\end{equation}
It increases strictly up to $\phi=\arg a$ and decreases strictly thereafter. Its unique rightmost point is $s=a$, a pole for $w$. It is not a pole for $-w$. Finiteness therefore allows a common line $0<c_0<\sigma$ lying to the right of all other poles for both signs. Lemma~\ref{laplace} gives
\[
 H_w(R)=a^{-b}e^{aR}+O(e^{c_0R}/R),
 \qquad H_{-w}(R)=O(e^{c_0R}/R).
\]

Let $F=E_{a,b}$ and suppose it has only finitely many nonreal zeros. Then $F(ir)$ and $F(-ir)$ are nonzero for all sufficiently large $r$. The spiral $wR^a$ hits the two imaginary half-axes alternately at radii $r=|w|R^\sigma$ tending to infinity. On the positive half-axis the preceding estimates give $\log|F(ir)/F(-ir)|\ge c_1 r^{1/\sigma}$, and on the alternating negative half-axis they give the opposite upper bound $-c_1r^{1/\sigma}$ for the same log ratio, with $c_1>0$.

Stirling's formula and the coefficient formula for the order of an entire function give $\operatorname{ord}F=1/\sigma$, since $\log|\Gamma(an+b)|=\sigma n\log n+O(n)$. The real zeros cancel in the Hadamard factorizations of $F$ and $F^\#(z)=\overline{F(\bar z)}$. Hence $F/F^\#=Qe^P$, with $Q$ rational and $P$ polynomial, absorbing any finite canonical factors into these terms. On $ir$ the log ratio is $\Re P(ir)+O(\log r)$. A real polynomial in $r$ with such an error cannot have the two alternating bounds just obtained. This contradiction proves the theorem.
\end{proof}

\begin{corollary}[Classification for positive second parameter]\label{classify}
For $b>0$ and $\Re a>0$, the set of parameters for which $E_{a,b}$ has only real zeros is exactly
\[
 \{(1,1)\}\ \cup\ \{(2,b):0<b\le3\}\
 \cup\ \{(a,b):a\in(2,\infty),\ 0<b\le b_*(a)\}.
\]
For real $0<a<2$ with $(a,b)\ne(1,1)$ there are infinitely many nonreal zeros and only finitely many real zeros. At $a=2$, all zeros are simple and negative for $0<b<3$, and all are double and negative at $b=3$. For $3<b<4$ only finitely many are real, and for $b\ge4$ none is real.
\end{corollary}
\begin{proof}
The assertions for $a>2$ and for nonreal $a$ are Theorems~\ref{main} and~\ref{complexmain}. For $0<a<2$ use \cite[Thm.~2.1.1]{ps}; the sole exception with $b>0$ is $E_{1,1}=e^z$. For $a=2$, use \cite{op} for $0<b<3$ and \cite[Prop.~19]{ggps} for $b>3$. At $b=3$ one has $E_{2,3}(z)=(\cosh\sqrt z-1)/z$, with the singularity at zero removed.
\end{proof}

At $a=2$ a nonreal zero persists under every positive increment of $b$, with threshold $3$. For every nonreal order in the right half-plane, the same persistence holds for all $b>0$. For real $0<a<2$, $a\ne1$, every parameter already gives nonreal zeros. At $a=1$ persistence fails: $E_{1,1/2}$ has nonreal zeros whereas $E_{1,1}$ is zero-free.

\section{Uniform location and rotation of the large zeros}\label{sec:large}
Consider the open set
\begin{equation}\label{D}
 \D=\{a:\Re a>0,\ \Re(1/a)<1/2\}
    =\{a:\Re a>0,\ |a-1|>1\}.
\end{equation}
It contains the half-plane $\Re a>2$ and also meets $0<\Re a\le2$. The condition has a direct meaning for Laplace inversion: the angular spacing of consecutive poles is less than the angular width of the right half-plane.

\begin{theorem}[All sufficiently large zeros]\label{high}
Put $\theta=\pi/a$ and $d=\sin\theta$. On compact subsets of $\D\times\{b:\Re b>0\}$ there are $N,C,\kappa>0$ such that, for integers $n\ge N$,
\begin{equation}\label{high-exp}
 z_n(a,b)=-\exp\!\left[a\Log\!\left(
 \frac{\pi(n-\tfrac12)+(b-1)\theta+\delta_n(a,b)}{d}\right)\right],
 \qquad |\delta_n(a,b)|\le Ce^{-\kappa n}.
\end{equation}
These zeros are distinct, simple, locally holomorphic in $(a,b)$, and exhaust the zeros outside a bounded disk, in the sense that every zero of sufficiently large modulus occurs in this list. The logarithm in \eqref{high-exp} is principal. For real $a>2$ and $b>0$ the zeros in this list are negative.
\end{theorem}
\begin{proof}
\emph{The two leading poles.}
Write $\theta=x+iy$ with $0<x<\pi/2$. Then $\Re d>0$ and $\tan(\arg d)=\cot x\,\tanh y$, so $|\arg d|<\pi/2-x$. Set $u_0=1/d$ and $w_0=-\exp(a\Log u_0)$. Both $s_\pm=u_0e^{\pm i\theta}$ lie in the right half-plane and their principal logarithms are $\Log u_0\pm i\theta$. Thus $s_\pm^a=w_0$ and
\[
 s_\pm=\cot\theta\pm i .
\]
They have equal positive real parts and consecutive arguments in the ordered pole set, since their angular difference is $2\pi\Re(1/a)$. By strict unimodality in \eqref{level}, every other pole has strictly smaller real part. Choose the line in Lemma~\ref{laplace} in this gap, with $c_0>0$. The gap persists for $u$ near $u_0$, $w=-\exp(a\Log u)$, and for small changes of the parameters. A pole entering the right half-plane through its boundary stays to the left of the chosen line.

\emph{Construction.}
For $R=\pi(n-1/2)$ use the coordinate
\[
 t=\frac{R+(b-1)\theta+\xi}{d},\qquad |\xi|\le1/4,\qquad u=t/R .
\]
For large $n$, the two leading poles are $ue^{\pm i\theta}$. Multiplying \eqref{contour} by the appropriate powers of $R$ and $t$ gives
\begin{equation}\label{phase}
 \frac a2\, t^{b-1}e^{-t\cos\theta}E_{a,b}(-t^a)
   =\cos\bigl(td-(b-1)\theta\bigr)+O(e^{-\kappa n})
   =(-1)^n\sin\xi+O(e^{-\kappa n}).
\end{equation}
Indeed $\Re(u\cos\theta)>c_0$ by a uniform margin, and the identity of the powers follows from $\Log(ue^{\pm i\theta})=\Log u\pm i\theta$. Rouché's theorem gives one simple zero in the disk in $\xi$, and \eqref{phase} gives the exponential bound. Its dependence is holomorphic by the implicit function theorem. The map $t\mapsto -t^a$ is locally conformal here. If two values of $t$ from different indices gave the same $z$, their principal logarithms would differ by $2\pi i k/a$. Their arguments both tend to $\arg(1/d)$, which forces $k=0$ for sufficiently large indices. Disjoint phase disks then imply equality of the indices.

\emph{Exhaustion.}
For an arbitrary $z\ne0$, write $z=R^a w$ with $R=|z|^{1/\Re a}$ and $|w|=1$. There is always at least one pole in the right half-plane, since the angular spacing is strictly less than $\pi$. By \eqref{level}, a tie for largest real part can only involve adjacent poles. In their logarithmic midpoint coordinate they have the form $ue^{\pm i\theta}$, and their common $a$th power is $-u^a$. The equality of real parts says $ud$ is real. It is positive: the imaginary part of the upper-angle pole is larger when the two real parts agree, and the difference of the poles is $2iud$. Thus $u=L/d$, $L>0$. The condition $|u^a|=1$ selects precisely one $L$, since this modulus is $L^{\Re a}|(1/d)^a|$. Conversely this positive rescaling of $u_0$ does give a tie. There is therefore a unique tie direction on the $w$-circle.

On a closed arc away from that direction, the single leading residue dominates with an exponential gap, using locally fixed vertical lines and a finite cover. Hence there are no zeros there for large $R$. Near the tie, take the local inverse $w=-u^a$ about $u=L/d$, put $t=Ru$, and apply the two-residue calculation as in \eqref{phase}. At a zero it yields
\[
 |\cos(td-(b-1)\theta)|\le Ce^{-\kappa R}.
\]
The real part of this phase is comparable to $R$ and positive. The identity $|\cos(X+iY)|^2=\cos^2 X+\sinh^2Y$ places the phase within $O(e^{-\kappa R})$ of a unique $\pi(n-1/2)$ with $n$ comparable to $R$. That zero is precisely the one already constructed. The separating lines, gaps and phase neighborhoods just used persist locally in parameters and direction. Finite covers give the stated compact uniformity. Finally, for real parameters conjugation preserves the phase disk and fixes its unique zero, so $t$ is positive and $z_n<0$.
\end{proof}

\begin{corollary}[Rotation under imaginary perturbations]\label{rotation}
Fix $a_0>2$ and $b>0$, both real. If $\varepsilon\to0$, $n\to\infty$ and $\varepsilon\log n\to\lambda\in\mathbb R$, then
\begin{equation}\label{rotation-eq}
 \frac{z_n(a_0+i\varepsilon,b)}{z_n(a_0,b)}\ \longrightarrow\ e^{i\lambda}.
\end{equation}
On a sufficiently small fixed interval of real $\varepsilon$, the continuous argument of $z_n(a_0+i\varepsilon,b)$, initially $\pi$, is strictly increasing for all sufficiently large $n$. For each fixed nonzero integer $k$, it equals $\pi+k\pi$ at a unique
$\varepsilon_{n,k}\sim k\pi/\log n$. At this crossing the zero is positive if $k$ is odd and negative if $k$ is even.
\end{corollary}
\begin{proof}
Let $t_n$ be the argument of $\Log$ in \eqref{high-exp}. Set $L_n=a\Log t_n$ and $C(a)=a\Log(\pi/d)$. Uniformly near $a_0$,
\[
 L_n=a\log n+C(a)+O(1/n).
\]
The remainder has first derivative $O(1/n)$ on smaller disks by Cauchy's estimate. Hence
\[
 L_n(a_0+i\varepsilon)-L_n(a_0)
   =i\varepsilon(\log n+C'(a_0))
      +O(\varepsilon^2+|\varepsilon|/n).
\]
Exponentiation proves \eqref{rotation-eq}. The derivative of the continuous argument is $\Re L_n'(a_0+i\varepsilon)=\log n+O(1)>0$ on the chosen interval. The change over either half of that interval tends to infinity in modulus, so existence, uniqueness and the stated equivalent follow.
\end{proof}

For each fixed nonreal $a\in\D$ the same expansion gives an unwrapped argument $\pi+(\Im a)\log n+\Im C(a)+O(n^{-1})$. It is unbounded in one direction and its consecutive increments tend to zero. Every open angular sector therefore contains infinitely many zeros.

\section{The first collision and its local consequences}\label{sec:local}
Fix $a_0>2$, put $b_0=b_*(a_0)$ and $z_*=-\tau(a_0)^{a_0}$, and let $F(a,b,z)=E_{a,b}(z)$. All unadorned derivatives of $F$ in the next statement are evaluated at $(a_0,b_0,z_*)$.

\begin{theorem}[Local form of the critical pair]\label{split}
Let $B$ be the local holomorphic extension of $b_*$. There are holomorphic functions $m(a,b)$ and $K(a,b)$ near $(a_0,b_0)$, with
\[
 m(a_0,b_0)=z_*,\qquad K(a_0,b_0)=K_0=\frac{2F_b}{F_{zz}}>0 ,
\]
such that the two zeros near $z_*$ are exactly
\begin{equation}\label{pair}
 m(a,b)\ \pm\ \sqrt{K(a,b)\bigl(B(a)-b\bigr)} .
\end{equation}
For real $h,\varepsilon$ and $(a,b)=(a_0+i\varepsilon,b_0+h)$ this gives, as an unordered pair,
\begin{equation}\label{unfold}
 z_\pm=z_*\ \pm\sqrt{K_0}\sqrt{-h+i b_*'(a_0)\varepsilon}
              + O(|h|+|\varepsilon|).
\end{equation}
A sufficiently small simple loop around $(\varepsilon,h)=(0,0)$ interchanges these two zeros. Every other zero returns to its initial value.
\end{theorem}
\begin{proof}
The change $z=-t^{a_0}$ is locally conformal at $t=\tau(a_0)$ and the prefactor $t^{b_0-1}$ is positive. Since $H=H_t=0$ and $H_{tt}>0$, it follows that $F_{zz}>0$. Proposition~\ref{slope} gives $F_b=\tau^{1-b_0}I_1>0$. By Weierstrass preparation,
\[
 F(a,b,z)=U(a,b,z)\big[(z-m(a,b))^2-D(a,b)\big]
\]
near the critical point, with $U$ a holomorphic unit, $U(a_0,b_0,z_*)=F_{zz}/2$, and $D(a_0,b_0)=0$. Hence $D_b=-K_0$. For real $a$ near $a_0$, the known double root implies $D(a,b_*(a))=0$. Holomorphic continuation gives $D(a,B(a))=0$ and division in $b$ gives $D=K(a,b)(B(a)-b)$, with $K(a_0,b_0)=K_0$.

For $r=|h|+|\varepsilon|$, the discriminant is $K_0(-h+i b_*'(a_0)\varepsilon)+O(r^2)$. The modulus of its linear part is bounded below by a positive multiple of $r$, by \eqref{slope-eq}. Its two square roots thus differ from the square roots of the linear part by $O(r^{3/2})$ after matching the signs, and $m=z_*+O(r)$. This proves \eqref{unfold}. The real map $(\varepsilon,h)\mapsto D(a_0+i\varepsilon,b_0+h)$ has nonsingular derivative at the origin, so its image along a small simple loop about that point winds once, up to orientation. The square root changes sign. Theorem~\ref{high} supplies single-valued holomorphic branches for all sufficiently large indices on a common parameter neighborhood. For the remaining finitely many simple zeros, take disjoint disks and shrink the neighborhood using Rouché's theorem. This proves the last assertion.
\end{proof}

For real $a=a_0$ the two zeros separate along the real axis for small $h<0$ and form the unique nonreal conjugate pair for small $h>0$. All other zeros remain real by simplicity, conjugation and the uniformity in Theorem~\ref{high}. For $h=0$ and $\varepsilon>0$ their initial displacement directions are $\pi/4$ and $5\pi/4$. The scales $\sqrt{|\varepsilon|}$ in \eqref{unfold} and $\varepsilon\log n$ in \eqref{rotation-eq} thus describe distinct responses to the same change of order.

\begin{corollary}[The modulus inequality near the threshold]\label{modulus}
For real $a>2$ and $0<b\le b_*(a)$ one has, for all $z\in\mathbb C$,
\begin{equation}\label{ineq}
 |E_{a,b}(z)|\ge E_{a,b}(\Re z).
\end{equation}
For each such $a$ there is an $\eta(a)>0$ such that \eqref{ineq} fails at a zero of $E_{a,b}$ whenever $b_*(a)<b<b_*(a)+\eta(a)$.
\end{corollary}
\begin{proof}
In the first range multiply $|1+z/r_j|\ge|1+\Re z/r_j|$ over the genus-zero product, including repeated zeros; see also \cite{ggps}. For $b$ just above $b_*(a)$, take either member $z$ of the nonreal pair in \eqref{pair}. Its real part tends to $z_*$ and is of the form $-t^a$ with $0<t<T_b$ by continuity. Lemma~\ref{sep} gives strict positivity of $E_{a,b}(-t^a)$ there. Thus $|E_{a,b}(z)|=0<E_{a,b}(\Re z)$.
\end{proof}

\begin{corollary}[Complete Bernstein characterization]\label{bern}
For real $a\ge2$, with $b_*(2)=3$, the normalized function
\[
 x\longmapsto \log\!\big(\Gamma(b)E_{a,b}(x)\big),\qquad x>0,
\]
is a complete Bernstein function if and only if $0<b\le b_*(a)$.
\end{corollary}
\begin{proof}
As observed in \cite{ggps}, the genus-zero product identifies this class from the zeros. In the all-real range its logarithm is $\sum_j\log(1+x/r_j)$, where $-r_j$ are the zeros with multiplicity. Each summand equals $\int_{r_j}^\infty x/[s(x+s)]\dd s$. Summation gives the complete Bernstein representation, with the required integrability following by evaluation at $x=1$. Conversely, a complete Bernstein function has a holomorphic extension to the slit plane $\mathbb C\setminus(-\infty,0]$. Its exponential agrees there with $\Gamma(b)E_{a,b}$ by the identity theorem. Hence all zeros must be real, and Corollary~\ref{classify} gives the stated range.
\end{proof}

The global converse to \eqref{ineq} for all $b>b_*(a)$ and the convexity of the boundary are further questions raised by \cite[Conj.~26]{ggps}. The slope formula proves strict growth of $b_*(a)/a$; it gives no sign for $b_*''$. On the complex side, the pair of right-half-plane poles in Section~\ref{sec:large} ceases to have a positive exponential gap on $|a-1|=1$. The qualitative classification in Corollary~\ref{classify} includes these orders. A uniform location formula for their large zeros requires a different estimate.

\appendix
\section{Explicit constants in the large-order estimates}
\begin{lemma}\label{arith}For real $a\ge3$ the following inequalities hold:
\begin{enumerate}
\item $\displaystyle \exp\!\left(\frac{a^2}{a^2+5/4}\right)+3\exp\!\left(-\frac{a^2}{a^2+a+2}\right)<4$.
\item For $y=a^2-2a+2$, $z=(a+1)^2$, $t=vz$, one has $\displaystyle \log\!\left(\frac{a t^{y-1}}{2\G(y)e^{ct}}\right)<-1/5$.
\end{enumerate}\end{lemma}
\begin{proof}For (i) put $r=5/(4a^2+5)$ and $s=(a+2)/(a^2+a+2)$. Taylor's inequalities give $e^{-r}\le1-r+r^2/2$ and $e^s\le1+s+s^2/[2(1-s/3)]$. Use $e<87/32$ and $3/e<138/125$, both immediate from the exponential series. It suffices that
\[
 4-\frac{87}{32}(1-r+r^2/2)-\frac{138}{125}\left(1+s+\frac{s^2}{2(1-s/3)}\right)>0.
\]
Multiply by $8000(4a^2+5)^2(a^2+a+2)(3a^2+2a+4)$. The resulting polynomial in $a-3$ has coefficients, in descending order,
\begin{gather*}
 68064,\ 1323040,\ 11036664,\ 51120056,\ 142870711,\\
 248700629,\ 278884519,\ 215002375,\ 100169374.
\end{gather*}
Their positivity proves the claim by a polynomial identity.

For (ii), let $x=1/(a+1)$, $u=(4a-1)/z$, so $y=z(1-u)$. The lower Stirling bound $\G(y)\ge\sqrt{2\pi}\,y^{y-1/2}e^{-y}$ bounds the logarithm in (ii) by
\begin{align*}
 -\log(2\sqrt{2\pi})+\log(1-x)+\tfrac12\log(1-u)
 + (y-1)\log v + z(1-\theta\cot\theta)
 -z\sum_{k\ge2}\frac{u^k}{k(k-1)}.
\end{align*}
Euler's sine product and its logarithmic derivative yield
\begin{align}
 \log v&\le\frac5{3a^2}+\frac5{9a^2(a^2-1)}, &
 1-\theta\cot\theta&\le\frac{10}{3a^2}+\frac{20}{9a^2(a^2-1)}.\label{trig}
\end{align}
Indeed the respective series are $\sum_{k\ge1}\zeta(2k)/(ka^{2k})$ and $2\sum_{k\ge1}\zeta(2k)/a^{2k}$, and $\zeta(2)<5/3$, $\zeta(4)<10/9$. Bound the above logarithm by the rational expression
\begin{align*}
 R={}&-\tfrac85-x-x^2/2-u/2-u^2/4-u^3/6-z\sum_{k=2}^5\frac{u^k}{k(k-1)}\\
 &+(y-1)\left(\frac5{3a^2}+\frac5{9a^2(a^2-1)}\right)
 +z\left(\frac{10}{3a^2}+\frac{20}{9a^2(a^2-1)}\right),
\end{align*}
using $\log(2\sqrt{2\pi})>8/5$ and the ordinary Taylor bounds for $\log(1-x)$ and $\log(1-u)$. Clearing the positive denominator $180a^2(a-1)(a+1)^8$ in $-1/5-R$ gives
\begin{align*}
 &792a^{11}+3804a^{10}+2650a^9-20798a^8-96503a^7-57633a^6\\
 &\hspace{8mm}{}-46891a^5-7435a^4+6627a^3+7387a^2+2800a+400.
\end{align*}
The first three terms divided by $a^8$ are at least $63570$. The absolute values of all negative terms divided by $a^8$ sum to at most $20798+96503/3+57633/9+46891/27+7435/81<61200$. This proves (ii).\end{proof}

\begingroup\small\raggedright

\endgroup
\end{document}